\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\Capacity}{\operatorname{Cap}}
\newcommand{\Sph}{\mathbb S^{n-1}}
\title{Global Bifurcation and Returning Branches in the Newtonian Capacitary Minkowski Problem}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle

\begin{abstract}
For Newtonian capacity in dimension at least three, we study all origin-symmetric solutions of the normalized capacitary Minkowski equation from the logarithmic exponent to the ordinary exponent. A priori nondegeneration and a monotone inverse put the complete solution set in finitely many analytic Fredholm charts. For every fixed positive smooth even density, the solution set and its similarity quotient are globally subanalytic after a finite-dimensional embedding. For an open dense set of densities, the full solution set is a finite disjoint union of analytic circles and compact intervals, with finite fibers at every exponent. We construct open sets with arbitrarily many interval components whose two endpoints both lie at the logarithmic exponent, and hence never reach the ordinary problem. The construction lets all opposite facet pairs vary independently.
\end{abstract}

\section{Setup and statements}
Let $n\ge3$, set $d=n-2$, and let $F(K)=\Capacity_2(K)^{1/d}$ for an origin-symmetric convex body $K$ with nonempty interior. Write $h_K$ for its support function and $\mu_2(K)$ for its Newtonian capacitary measure, i.e.\ the Gauss-map image of $|\nabla U_K|^2$ times surface measure, with $U_K$ the exterior equilibrium potential. For an even, positive, smooth probability density $\rho$ on the sphere and $0\le p\le1$, put
\[
 \Phi_p(K)=
 \frac{h_K^{1-p}\mu_2(K)}{\int_{\Sph}h_K^{1-p}\dd\mu_2(K)}.
\]
We consider $\Phi_p(K)=\rho\dd\omega$ modulo dilation, where $\dd\omega$ is spherical area. We distinguish these dilation classes from full similarities, which may also rotate the body. The topology on densities below is the smooth topology, relative to the positive even probability densities.

\begin{theorem}\label{thm:analytic}
For fixed $\rho$, the full solution set over $0\le p\le1$, and its quotient by similarity, admit finite-dimensional globally subanalytic realizations respecting the projection to $p$. Each has finitely many connected components. Its projection is topologically trivial over each open interval of a finite partition of $[0,1]$ into points and open intervals. At any fixed $p$, infinitely many similarity classes imply a real-analytic arc of pairwise nonsimilar solutions, with support functions analytic as a Banach-space-valued map. The theorem does not assert existence of such an infinite fiber for smooth Newtonian data.
\end{theorem}

\begin{theorem}\label{thm:generic}
For an open dense set of $\rho$, the solution set modulo dilation is a finite disjoint union of real-analytic circles and closed intervals. Its boundary is precisely the fibers at $p=0,1$. The function $p$ is nonconstant on each component and has only finitely many critical points. In particular every fiber is finite, and outside a finite set of parameter values the solutions are nondegenerate and odd in number. Any prescribed finite set of parameters can be made regular in the same open dense assertion.
\end{theorem}

\begin{theorem}\label{thm:many}
For every integer $r\ge1$ there is a nonempty open set of positive smooth even densities for which Theorem~\ref{thm:generic} holds and, in addition, there are at least $r$ interval components with both endpoints at $p=0$. Exactly one interval connects $p=0$ to $p=1$. The $p=0$ solutions are pairwise nonsimilar and number at least $2r+1$. Every returning interval has an interior strict local maximum of $p$.
\end{theorem}

The ordinary capacitary Minkowski theorem and its uniqueness up to scaling in normalized form are classical \cite{Jerison,Akman}. The earlier first edition \cite{First} already gives arbitrarily large finite multiplicity for smooth positive data and infinite multiplicity for a countably atomic datum at a fixed exponent. Those do not give the global family or the generic solution-space topology above. In particular, persistence in a symmetry-restricted class is not itself an open-family persistence statement in the full even space; Section~\ref{sec:many} uses independent opposite facet pairs.

\section{Uniform geometric bounds}
We use the capacitary Brunn--Minkowski inequality, its equality case, the Hadamard variation, and weak continuity of ordinary capacitary measures \cite{Akman,Jerison}. For an even spanning positive measure $\xi$ let $\mathcal R(\xi)$ be the support function of its ordinary normalized solution, with circumradius one. The map $\mathcal R$ is continuous from weak convergence of such measures, with spanning limit, to uniform convergence. One proof is to maximize $F$ with $\int h_K\dd\xi=1$. The ordinary solution is the unique maximizer in this class by the concavity supporting-plane inequality and its equality case, also against lower-dimensional competitors by approximation along segments. For weakly convergent data with spanning limit the circumradii of the maximizers are uniformly bounded, since their reciprocal bound is $\min_{|e|=1}\int|e\cdot u|\dd\xi$; this minimum stays positive. Upper semicontinuity of capacity for Hausdorff convergence follows from continuity from outside on compact sets. Apply this to a convergent subsequence and compare to every fixed competing body, renormalized for each input measure. The limit is the unique maximizer for the limiting measure. Renormalizing by circumradius proves the assertion.

\begin{lemma}\label{lem:bounds}
For $0\le p\le1$, the solutions with circumradius one have uniformly positive inradius, depending only on $n$ and an upper bound for the density. No common positive lower bound for the densities is needed.
\end{lemma}
\begin{proof}
An even probability measure with bounded density and a solution obey
\[
 \frac{F(L)}{F(K)}\le
 \frac{\int h_L h_K^{p-1}\dd\nu}{\int h_K^p\dd\nu}
 \qquad\bigl(\nu=\Phi_p(K)\bigr).
 \tag{2.1}
\]
This is the concavity supporting-plane estimate for $F$. Suppose bodies degenerate along a sequence, passing to a Hausdorff limit and weakly convergent densities after taking a subsequence. If the limit has dimension at least two, the approximants contain a two-dimensional disk of a fixed radius, with possibly changing direction and center zero. This follows by keeping a uniformly nondegenerate pair of independent directions from the limit and taking their symmetric convex hull. The spherical measure of directions whose projection to a fixed plane has length at most $u$ is $O(u^2)$ uniformly in that plane. Hence $h^{p-1}$ is uniformly integrable relative to the bounded densities. Truncation shows that the weighted measures $h^{p-1}\nu$ have the expected weak limit. It is absolutely continuous, nonzero and spanning, so continuity of $\mathcal R$ excludes degeneration.

The remaining limit is a segment. In each body let $S=[-e,e]$ be a maximal segment and $a$ its largest distance from this axis. Then $a\to0$, $K\subset S+a\mathbb B$, and for some unit $v\perp e$,
\[
 h_K(u)\ge\max\bigl(|e\cdot u|,(a/2)|v\cdot u|\bigr).
\]
Subtract the axial component of a point attaining the distance, and use convexity and symmetry to get the second segment. Pick $0<b<1$. In polar coordinates on the $(e,v)$-plane, the negative radial moment of order $1+b$ is integrable while the angular integral is bounded by a constant times $\int_0^1(a+s)^{-1-b}\dd s$. Thus $\int h^{p-1}\dd\nu=O(a^{-b})$. The denominator in (2.1) is uniformly bounded below, because $h^p\ge |e\cdot u|$ and the bounded-density measure of a thin orthogonal belt is uniformly small. Taking $L=K+s\mathbb B$ gives
\[
 F(K+s\mathbb B)\le (1+O(sa^{-b}))F(K).
 \tag{2.2}
\]

Set $m=n-1$. For $n\ge4$, $\Capacity_2(S+s\mathbb B)\asymp s^{m-2}$. For $n=3$, instead,
\[
 \Capacity_2(S+s\mathbb B)\sim 2|\mathbb S^1|/\log(1/s).
\]
For completeness, upper bounds use radial cutoffs in the distance to the segment: linear between $s$ and $2s$ in the power case and logarithmic between $s$ and $1$ in the critical case. The area of a distance shell is
$2|\mathbb S^{m-1}|r^{m-1}+|\mathbb S^{n-1}|r^{n-1}$.
For the lower bound the potentials tend to zero in $L^2$ on a fixed bounded exterior annulus, by the upper bound and homogeneous Sobolev. Thus one can choose $R_s\in[1,2]$ where their spherical transverse traces on $x\in[-1,1]$ tend to zero in $L^2(\dd x\,\dd\theta)$. Cauchy--Schwarz on each transverse radial line from $s$ to $R_s$ gives energy at least
\[
 \frac{2|\mathbb S^{m-1}|+o(1)}{\int_s^{R_s}r^{1-m}\dd r}.
\]
This proves both claims with the stated critical constant. Choose $b<\delta<1$ and $s=a^\delta$. Then $sa^{-b}\to0$, but monotonicity and the tube bounds give
$\Capacity_2(K+s\mathbb B)/\Capacity_2(K)\to\infty$ in the power case, and $\liminf$ at least $1/\delta>1$ in the critical case. Both contradict (2.2).
\end{proof}

\section{Analytic Fredholm charts}
Let $H_p(h)=(\int h^p\rho\dd\omega)^{1/p}$, with $H_0(h)=\exp(\int\log h\,\rho\dd\omega)$. This defines an analytic function of $(p,h)$ near the compact parameter range on the positive cone, including $p=0$ by the logarithmic series. We normalize $H_p=1$. Put
\[
 Q(h)\dd\omega=\frac{\mu_2(K)}{d\,\Capacity_2(K)},\qquad
 B_p(h)=H_p(h)^{1-p}h^{p-1}\rho .
\]
These are the derivatives of $\log F$ and $H_p$, respectively. Their equality is equivalent to the normalized equation: pairing against $h$ gives $1=H_p(h)$, and conversely the total masses are fixed by the same pairing. Any weak solution is smooth and uniformly strictly convex individually. Its ordinary capacitary measure has density a positive constant times $h^{p-1}\rho$, initially Lipschitz. Jerison's regularity theorem (including the proportional formulation in dimension three) gives $C^{2,\alpha}$ boundary. Positivity of the potential gradient and bounded density imply an upper bound for the surface area measure density, hence a strictly positive lower curvature bound via the Gauss area formula on boundary patches. The Gauss map is locally invertible, so the support function is $C^{2,\alpha}$; repeated regularity gives smoothness. See \cite[Theorem 0.8 and Section 7]{Jerison}.

In $X=C^{2,\alpha}_{\rm even}$ and $Y=C^\alpha_{\rm even}$ the map $Q$ is analytic near any smooth solution. To verify this rather than assume a shape differentiability theorem, write $x_h(u)=h(u)u+\nabla_S h(u)$ and extend $x_h-x_{h_*}$ in a fixed short collar of the smooth reference boundary. Adding this extension to the identity gives an affine-in-$h$ $C^{1,\alpha}$ diffeomorphism, fixed away from the collar. Pulling back the exterior Laplace equation gives divergence-form coefficients $|\det D\Psi|D\Psi^{-1}D\Psi^{-T}$, analytic in $C^\alpha$. Subtract the reference potential. The resulting zero-boundary function $v$ solves on the fixed exterior domain
\[
 v=\Delta_D^{-1}\operatorname{div}((I-A_\Psi)\nabla(U_*+v)).
\]
The fixed inverse on collar-supported $C^\alpha$ vector fields is bounded into collar $C^{1,\alpha}$, by the finite-energy estimate followed by the local boundary Schauder estimate. Neumann series therefore gives analytic dependence. Taking the boundary gradient, normal component, and capacity flux gives the analytic formula
\[
 Q(h)=
 \frac{g_h^2\det(\nabla_S^2h+hI)}{d\,\Capacity_2(K)},\qquad
 g_h(u)=-u\cdot\nabla U_h(x_h(u)).
\]

At a smooth solution, the principal part of $DQ$ is
$Q\,\mathrm{tr}((\nabla_S^2h+hI)^{-1}\nabla_S^2 b)$.
Indeed the shape derivative of the equilibrium potential at fixed exterior points is harmonic with boundary value $g_h b$, so its effect on the boundary gradient, including evaluation transport, is bounded from $C^{2,\alpha}$ to $C^{1,\alpha}$ by Schauder. The capacity derivative is finite rank. The principal part minus the identity is an isomorphism by the maximum principle and method of continuity, restricted to even functions by symmetry. Thus $DQ$ and $D_h(Q-B_p)$ are Fredholm of index zero.

Since $\log F$ is concave, $A(h)=h-Q(h)$ is injective on the positive-curvature cone by
\[
 \langle A(h)-A(k),h-k\rangle_{L^2}\ge \|h-k\|_{L^2}^2.
\]
Its derivative at any smooth solution is invertible by the same inequality and index zero. The analytic local inverses $S$ patch where defined. The geometric bounds and weak continuity give a Hausdorff convergent subsequence of any solution sequence with convergent densities and parameters, and the limit is a smooth solution. Uniform Lipschitz bounds on supports imply convergence in $C^\alpha$, so $h_j-B_{p_j}(h_j)$ tends in $Y$ to $h-B_p(h)$. Applying the local inverse and its global injectivity gives convergence in $X$. This proves strong compactness, without assuming nondegeneracy of the original equation.

\section{The topology of the full family}
Write $E(p,h)=Q(h)-B_p(h)$. Analytic Lyapunov--Schmidt reduction expresses the zero set near any solution as an analytic graph over the zero set of a finite-dimensional analytic map, in coordinates $p$ and a complement-projection to the kernel. The latter coordinates can be chosen as finitely many linear combinations of spherical harmonic coefficients, since those coefficients separate the finite-dimensional kernel. Cover the compact solution set by finitely many such charts. The coefficient maps together with $p$ separate nearby pairs; pairs not covered by a common chart form a compact set, so finitely many further coefficients and $p$ separate these pairs as well. Taking all coefficients through a sufficiently large degree gives an equivariant embedding in a finite-dimensional space. Each local graph, restricted to smaller compact coordinate boxes, has compact semianalytic domain and analytic parametrization to this space on a neighborhood of the box. Its image is globally subanalytic, and finitely many images give the full embedded solution set.

If two normalized solutions at the same $p$ are similar, their centers are zero and the orthogonal part lies in the stabilizer $G_\rho$ of $\rho$. Their normalizations then force dilation factor one. The coefficient embedding is $G_\rho$-equivariant. Finitely many invariant polynomials separate the orbits of this compact orthogonal group: averaging polynomial approximations of a separating continuous function separates two given orbits, and Noetherianity applied to all differences $P(x)-P(y)$ makes the separating family finite. Their image, together with $p$, gives a compact globally subanalytic model of the quotient. A globally subanalytic set has finitely many components, and the globally subanalytic Hardt trivialization theorem applied to the projection gives a finite partition of the base \cite{Hardt,vdD}. At a fixed $p$ with infinitely many orbits, take a local graph accumulating on some limit orbit, impose that the invariant polynomial vector differ from the limiting vector, and use analytic curve selection. Shrinking the arc makes its invariant squared distance from the limit strictly increasing (analytic and not identically zero). Lifting through the chart gives the required arc. This proves Theorem~\ref{thm:analytic}.

Here is the generic refinement. At a solution, homogeneity gives $D_hE[h]=-Q$. A smooth even mean-zero perturbation of the density enters $D_\rho B_p$ by a positive smooth factor times this perturbation, plus a scalar multiple of $B_p$. Together with the $h$ direction this spans the smooth target functions modulo the image of $D_hE$. The latter operator is a symmetric Hessian for the $L^2$ pairing, since $E$ is the derivative of $\log F-H_p$. Its kernel identifies with the dual of the finite-dimensional cokernel via the integral pairing: symmetry gives the inclusion, independence follows from pairing with the kernel itself, and the dimensions agree by index zero. Smooth perturbations separate that finite-dimensional kernel, proving surjectivity without a density claim in the full big H\"older space. By strong compactness finitely many common smooth density directions achieve surjectivity over the full family and over the prescribed finite slices, including both endpoints. Apply finite-dimensional Sard to the projection of the augmented zero-set manifold onto this finite-dimensional perturbation space, on each of the finitely many types of strata (interior and the prescribed slices). This yields arbitrarily small perturbations where the full derivative is surjective and the sliced derivatives at those parameters are isomorphisms. Strong compactness makes these conditions open. The analytic implicit function theorem thus gives a compact real-analytic one-manifold with boundary exactly at the two ends of the parameter interval.

To exclude a component contained in a level of $p$, note that an interval component with boundary cannot be vertical by the slice regularity at the endpoints. If a circle is vertical, maximize $\partial_p H_p$ on it. At a maximizing point the nonzero tangent $b$ satisfies $D_hE[b]=0$ and
\[
 \langle b,\partial_p E\rangle=-D_h(\partial_pH_p)[b]=0 .
\]
By symmetry this annihilates the full derivative, contrary to surjectivity. Consequently the derivative of $p$ has finitely many zeros: isolated analytically on each component, with no accumulation at the ends by slice regularity. Every fiber is finite.

Finally, the degree for fixed $p$ is one. On neighborhoods of the compact zero set use $S(h-B_p(h))$ as a locally compact fixed-point map: a sufficiently small bounded $X$-neighborhood maps to a relatively compact $Y$-neighborhood inside the domain of a local inverse. Strong compactness, excision, and fixed-point degree continuation give a degree independent of $p$. At $p=1$ there is exactly one solution $h_*$ and the map can be changed near it to $S((1-t)h+t h_*-\rho)$ for $0\le t\le1$. A fixed point obeys $Q(h)=\rho+t(h-h_*)$, whence $h=h_*$ by monotonicity (for $t=0$ use ordinary uniqueness). At $t=1$ the map is constant, of index one. Thus each regular fiber has odd size, because its local indices are $\pm1$. This proves Theorem~\ref{thm:generic}.

\section{Independent facet pairs and returning branches}\label{sec:many}
\begin{lemma}\label{lem:stretch}
Let $D$ be a rectangular plate in a hyperplane, with relative largest half-edge one. Stretch one largest half-edge by a factor $L$ to form $D_L$. There are constants $L>1,\eta>0$ such that
\[
 \frac{F(D_L)/F(D)-1}{L-1}>\frac1{n-1}+3\eta
\]
uniformly once the smallest half-edge is sufficiently small.
\end{lemma}
\begin{proof}
The capacity of $D$ tends to zero, since it lies in a vanishing neighborhood of a bounded codimension-two rectangle (use the logarithmic cutoff in the two transverse coordinates, multiplied by a fixed longitudinal cutoff). Split the largest direction into $k$ equal closed pieces; a congruent piece $P$ has $C(P)\ge C(D)/k$ by subadditivity, with $C=\Capacity_2$. If $L=1+(1+\xi)/k$, one can instead fit $k+1$ copies of $P$ in $D_L$ with pairwise gaps at least $2\xi/k^2$ in that direction. The equally weighted mean of their equilibrium probability measures has Newtonian energy at most $( (k+1) C(P))^{-1}+O_{k,\xi,n}(1)$: the self-energy is $1/C(P)$ and the cross-energies are bounded by the gaps. Since $1/C(D_L)$ is the minimum such energy, the limiting lower difference quotient is at least
\[
 \frac{k}{1+\xi}\big((1+1/k)^{1/(n-2)}-1\big).
\]
Choose $\xi>0$ small and then $k$ large, using $1/(n-2)>1/(n-1)$.
\end{proof}

Put $m=n-1$. In coordinates $(x,z,y_2,\ldots,y_m)$ take the opposite normal pairs from the directions $e_x,e_{y_2},\ldots,e_{y_m}$ and $M$ distinct directions $(\lambda_i,1,0)$; normalization of the latter directions only rescales height coordinates. For each $y$-pair give mass $1/m$, to each additional pair give mass $\varepsilon$, and to the $x$-pair give mass $1/m-M\varepsilon$. At $p=0$ designate one additional direction $i$ to be thin, writing $Z=z+\lambda_i x$ with constraint $|Z|\le t$. Each of the other planar constraints, indexed by $J$, is $|x+m_jZ|\le b_j$ where $m_j$ are distinct. On $[-t,t]$ prescribe a concave right boundary with slopes $-m_j$ in decreasing order and length fractions $s_j$ with $\sum_J s_j=1$, and value $c$ at zero. Its lines determine the $b_j$; its centrally opposite left boundary is consistent when $t$ is small. A line with $s_j=0$ has zero facet area. At $t=0$ the plate has half-edges $d_1=(1+\lambda_i^2)^{1/2}c$ and the $y$-heights $d_l$. Write $w_l=\log d_l$, $\sum w_l=0$, $\max w_l\le R$. First take $R$ large enough for Lemma~\ref{lem:stretch} on each face $w_l=R$.

For a height vector $h$, denote the intersection of all these halfspaces by $P(h)$ and $G(h)=F(P(h))$. It is concave and positively homogeneous by Minkowski inclusion; $G_j$ is proportional to the ordinary capacitary mass of facet pair $j$, including zero for a missing facet. This differentiability follows from the supporting-plane inequality in both directions and weak continuity on a fixed finite normal list. Hence the normalized logarithmic masses are $E_j=h_jG_j/G$. The thin pair always has positive mass for $t>0$ and $E_i\to0$ uniformly as $t\downarrow0$. Indeed concavity in $t$ bounds $tG_i$ by the difference between the current body and the plate at the same other heights; the plate capacities converge uniformly to those of the indicated positive-relative-width plates (the compact shape box fixes lower and upper half-edge bounds). Monotonicity, dilation continuity of plates, and outside continuity suffice for this convergence.

Group the other masses into $B_1=\sum_{j\in J}E_j$ and $B_l=E_{y_l}$ for $l\ge2$. On the face $w_l=R$, one has $B_l>1/m+2\eta$ for all sufficiently small $t$: in (2.1)'s concavity estimate for $G$ use the difference quotient obtained by multiplying the corresponding height or all $J$ heights by $L$. The comparison bodies converge uniformly to the plate with the corresponding largest half-edge stretched, so Lemma~\ref{lem:stretch} applies. Let $\alpha_j$ be the target masses and $D_j=E_j-\alpha_j$, $D_J=\sum_JD_j$. The mass zero condition is equivalent to the zero of the three blocks
\[
 D_i,\qquad (B_l-1/m+\varepsilon\mathbf1_{l=1}+D_i/m)_l,\qquad
 (D_j-s_jD_J)_{j\in J}.
\]
The last two blocks are sum-zero, and the change of coordinates on the mass difference is invertible. Choose a small upper $t$ for all $i$ so that the resulting regions are disjoint modulo scaling: only the distinguished height is small, and all others have a fixed positive lower bound. Choose $\varepsilon$ below the minimum of the positive thin-pair mass at this upper bound, with $M\varepsilon<1/m$ and $\varepsilon<m\eta$. Then choose the lower $t$ with $E_i<\varepsilon$. On its two faces the first block has opposite signs; on $w_l=R$ the second block has positive $l$-component; on $s_j=0$ the third block has negative $j$-component. Straight-line homotopy to the product of the differences from interior centers preserves these signs. Thus the local Brouwer degree has absolute value one. At zeros all constraints are facets. The parameters are coordinates on the normalized heights in this region: the adjacent breakpoints recover $s$, the graph at zero recovers $c$, and the remaining heights recover $w$ with the scale fixed. Invariance of domain applies to this continuous injective coordinate parametrization in the interior.

\section{Persistence and the end-to-end count}
Normalize the support at a fixed $y$-normal to one and number that normal as $0$. For the positive atomic datum above, the fixed-point map $h\mapsto\mathcal R(h^{-1}\nu)$ with this normalization factors as $BP$, where $P$ evaluates at the given normals and $B$ solves the ordinary atomic problem and returns the continuous support function. The solution of that ordinary problem has precisely the prescribed facet pairs (all have positive measure). Indeed enlarging such a maximizer to the intersection of its halfspaces at the atoms does not change the linear constraint, and strict monotonicity of capacity forces equality of the bodies. The weak fixed-point map is compact on neighborhoods bounded above and below.

For an input height vector $h=(1,h')$, set $k=PBh$, write $g_j=\partial_jG$, and observe
\[
 \frac{g_j(k)}{g_0(k)}=\frac{\alpha_j}{\alpha_0h_j}.
\]
In a neighborhood with all facets active, the degree of the mass equation equals, up to sign, that of $g'(h)/g_0(h)-g'(k)/g_0(k)$, by the linear coordinates $D_j-(\alpha_j/\alpha_0)D_0$ and positive diagonal factors. Replace both denominator powers by $s$ from one to zero. If there is a zero at unequal normalized heights, then after interchanging $h,k$ if necessary one has
$g'(h)=\lambda g'(k)$ with $\lambda=(g_0(h)/g_0(k))^s\ge1$. The strict concavity supporting-plane inequality at $k$ gives
\[
 g_0(h)+h'\cdot g'(h)<g_0(k)+h'\cdot g'(k).
\]
It is strict by the capacity Brunn--Minkowski equality statement and fixed normalization. It implies $g_0(h)<g_0(k)$, a contradiction for $s>0$; for $s=0$, interchanging the roles gives the opposite strict inequality. At $s=0$ strict monotonicity also gives
$(g'(h)-g'(k))\cdot(h'-k')<0$. Thus the vector can be homotoped to $k'-h'$ without introducing new boundary zeros. This establishes the nonzero index of $I-PB$ on each region, after excising to active facets. The equality of the fixed-point indices of $PB$ and $BP$ is the usual commutativity property, or follows by eliminating the two coordinates in turn from $(h-Bk,k-Ph)$ on a neighborhood of its fixed-point graph. Thus there are $M$ disjoint nonzero-index regions in the full even continuous-function space.

These indices persist for weakly close even data. Indeed a sequence of boundary fixed points of the segment of data would have uniformly bounded and bounded-below supports on the chosen neighborhoods. The weighted measures have a weakly convergent subsequence whose limit is bounded above and below by constant multiples of the reference atomic measure, so $\mathcal R$ produces a uniform subsequential limit. Then the weights converge as well, giving a reference boundary fixed point, a contradiction. Smoothing the atomic datum and adding a small positive constant gives a nonempty open set of positive smooth even data with at least $M$ distinct dilation classes at $p=0$.

Take $M=2r+1$ and intersect with the open dense condition of Theorem~\ref{thm:generic}, including both end slices. Impose also the open dense condition that the orthogonal stabilizer of $\rho$ is $\{\pm I\}$. This follows by splitting the eigenvalues of the quadratic moment matrix via a degree-two harmonic perturbation and, in its fixed eigenbasis, perturbing degree four to make every mixed moment $\int u_i^3u_j\rho\dd\omega$ nonzero, $i\ne j$. The degree-four harmonic projection of $x_i^3x_j$ is nonzero, since the polynomial is not divisible by $|x|^2$; degree-four harmonic perturbations leave the quadratic matrix fixed. The remaining diagonal sign changes must all have the same sign. Thus at each $p$ distinct normalized supports are nonsimilar. At $p=1$ there is exactly one boundary point of the one-manifold, hence exactly one interval joins it to the $p=0$ slice. Every other interval has endpoints at $p=0$, giving at least $r$ such components. Its parameter function is positive inside (a point over an endpoint of the base is a boundary point of the manifold), nonconstant and analytic, so each maximum is a strict local maximum. This proves Theorem~\ref{thm:many}. At $p=0$, any desired positive unnormalized total mass is recovered by a unique dilation, since the measure scales by the degree $n-2$. No such claim of a single unnormalized datum over all $p$ is made.

\noindent AI tools used: ChatGPT.
\end{document}